\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,microtype}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\makeatletter
\AtBeginDocument{\let\uppercasenonmath\@gobble}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\authors}{}{}
\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}{\the\toks@}{}{}
\makeatother
\hypersetup{pdfauthor={Cristian Bulgaru},pdftitle={Closed-Cube Radical Covers and Sharp Adaptive Character-Tree Constants on Elliptic Curves}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Fp}{\mathbb F_p}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\title[Radical covers and character trees]{Closed-Cube Radical Covers and Sharp Adaptive Character-Tree Constants on Elliptic Curves}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{December 2026}
\begin{document}
\begin{abstract}
Let \(E\) be an elliptic curve in odd characteristic. We determine the least degree of a separable cover on which powers of translated abscissae admit radical witnesses of prescribed pole degree. For every exponent modulus below the characteristic and every height budget in the closed cube, a compositum of single-center radicals attains the minimum, provided no active exponent has order two. The first integer height at which this conclusion fails depends on the parity of the modulus. The proof combines a divisor estimate, Newton polygons, and a finite exhaustion of rational slope intervals. Over prime fields we give an exact trace formula for shifted powers, including the fibers deleted from the affine sum. We also compute the weighted Fourier norms of adaptive binary character trees with real or complex outputs and obtain sharp complex bounds at every depth for arities four and six. For real leaves at arities five and six a finite pruning argument gives exact limiting constants. These norms bound correlation with elliptic group characters even when a query uses arbitrarily large exponents.
\end{abstract}
\maketitle
\section{Two extremal problems}
Write \(k=\overline{\mathbb F}_p\), \(K=k(E)\), \(E:y^2=f(x)\) with \(f\) a separable cubic, and \(O\) for the origin. Fix \(2\le m<p\), distinct \(a_i\) with \(f(a_i)\ne0\), \(g_i=x-a_i\), and \(e_i\in\mathbb Z/m\mathbb Z\). Write \(\|v\|_m=\min_{b\in\mathbb Z}|v-mb|\), \(\|v\|=\operatorname{dist}(v,\mathbb Z)\), \(n_i=m/(m,e_i)\). A finite separable extension \(L/K\) of degree \(D\) realizes a budget if
\[
 g_i^{e_i}=h_iw_i^m,\qquad h_i,w_i\in L^\times,\qquad \deg_L(h_i)\le H_i.
\]
Degree means total pole degree on the complete curve. Changing the representative of \(e_i\) changes \(w_i\) by a power of \(g_i\). Define the integer
\[
 B_{\le}=\min\left\{Q=\prod_i q_i:\ 1\le q_i\le n_i,\quad
 2(Q/q_i)\|q_i e_i\|_m\le H_i\text{ for each }i\right\}.
\]
\begin{theorem}[Minimum cover degree]\label{th:cover}
If \(0\le H_i\le m\) and every nonzero \(e_i\) satisfies \(2e_i\ne0\bmod m\), the least realizing degree is \(B_{\le}\). More precisely,
\begin{enumerate}[label=\textup{(\roman*)}]
\item The two-coordinate bound holds also when a witness generates the entire extension.
\item Successive norm descent proves \(D\ge B_{\le}\) for arbitrary arity.
\item A lower-hull bound gives a second closure for pairs of proper positive-area fields, combined with the same descent in the residual cases.
\item The radical compositum attains the minimum. The first enlarged integer ceiling admitting a failure is \(m+1\) for odd \(m\ge3\), and \(m+2\) for even \(m\ge4\).
\end{enumerate}
\end{theorem}
Each zero coordinate has \(n_i=q_i=1\) and cost zero. After deleting it, extend any witness family by \(h_i=w_i=1\) for representative zero, or by \(h_i=1,\ w_i=g_i^k\) for integer representative \(e_i=km\). Restricting a realization deletes the same coordinates and leaves the other row costs unchanged. With no active coordinate the degree-one identity cover attains the empty product. This includes \(m=2\). For odd \(m\), every nonzero coordinate survives the order-two exclusion. Henceforth write \(\alpha_i=\|e_i\|_m/m\in(0,1/2)\), \(\beta_i=H_i/(2m)\). Inverting a witness and multiplying by a power of \(g_i\) allows the positive centered representative.

For the second problem take \(p>3\), \(f\in\Fp[x]\) with leading coefficient \(A\), \(a\in\Fp,\ c\in\Fp^\times\), a group character \(\psi\) of \(E(\Fp)\), and the quadratic character \(\chi\), extended by zero. Write \(M=p-1\) and
\[
 S_e=\sum_{P\ne O,\ x(P)\ne a}\psi(P)\chi((x(P)-a)^e+c).
\]
Choose \(d,u\ge1\) with \(de\equiv u\bmod M\). Set \(g=(d,M)\), \(D_0=d/g\) odd, \(U=u/g\), and assume \(p\nmid D_0U\). For a primitive root \(\gamma\), let \(\lambda_k=\gamma^k\), \(F_k(t)=f(a+\lambda_kt^{D_0})\), \(H_k(t)=\lambda_k^et^U+c\), \(b_k=\deg\gcd(F_k,H_k)\). Set \(\delta=\mathbf1_{f(a)=0}\), \(s_g=(2,g)\).
\begin{theorem}[Completed power-shift sum]\label{th:shift}
Suppose \(b_k<U\) for every \(0\le k<g\). With \(T=(\Fp^\times)^g\), put
\[
 B_c=\sum_{k=0}^{g-1}\ \sum_{\substack{t\in T\\H_k(t)=F_k(t)=0}}
 \psi(a+\lambda_k t^{D_0},0)\,
 \chi\bigl(H'_k(t)/F'_k(t)\bigr).
\]
Then
\[
 \left|S_e+\chi(A)^e+\chi(c)\sum_{x(P)=a}\psi(P)+B_c\right|
 \le \left(C_\delta-2\sum_k b_k\right)\sqrt p ,
\]
where \(C_0=3d+2u-2-s_g\) and \(C_1=2d+2u-2s_g\). The right-hand coefficient is the average cohomological dimension summed over the cosets. Table~\ref{tab:local} gives the individual traces, also for the trivial characters.
\end{theorem}
The cover problem is geometric, even when the centers do not descend to the prime field. The character problem counts rational points. Classical inputs include Kummer theory and local ramification \cite{stichtenoth,serre}, the Weil bounds \cite{weil,deligne1,deligne2}, and Fourier analysis on finite groups \cite{terras,lidl}. Section~\ref{sec:tree} identifies which correlation estimates require the shifted sum.

\section{The height cube}\label{sec:cover}
\subsection{Divisor and polygon reductions}
\begin{lemma}[Coefficient rigidity]\label{lem:div}
If \(g=x-a\), \(f(a)\ne0\), \(0<r\le m/2\) and \(z\in K^\times\setminus(k^\times\cup k^\times g)\), then \(\deg_K(g^r/z^m)\ge2m-r\).
\end{lemma}
\begin{proof}
Write \((g)=P+(-P)-2O\), with three distinct points. For \(N=\deg z\), let \(i\) count the distinct zeros of \(z\) in \(\{P,-P\}\) and \(j=\mathbf1_{\operatorname{ord}_O z<0}\). Adding the positive parts of \(r(g)-m(z)\) gives the exact identity
\[
 \deg(g^r/z^m)=mN+2r-ri-2rj.
\]
Indeed the cancellation of positive with negative multiplicities occurs only at common zeros or common poles of \(g,z\). At each common zero it is \(r\), and at the common pole it is \(2r\le m\). Nonconstant functions on a genus-one curve have \(N\ge2\). If \(N\ge3\), the result follows from \(mN-2r\ge2m-r\). At \(N=2\) the only remaining possibility is \(i=2,\ j=1\). The zeros are \(P,-P\) and the poles \(O,Q\), with multiplicity allowed. The sum of a principal divisor is zero in the elliptic group \cite[Ch.~III]{silverman}. Thus \(Q=O\) and \(z/g\) is constant. In particular \(z=x-b\), \(b\ne a\) nonbranch, has \(i=0,j=1\) and gives degree \(2m\), concentrated at its two zeros. For \(m/2<r<m\), the involution \((r,z)\mapsto(m-r,g/z)\) reciprocates the quotient and preserves the excluded pair of constant multiples. Thus the general lower bound is \(2m-\min(r,m-r)\).
\end{proof}
For a row drop its index, let \(d=[K(w):K]\), \(R=D/d\), and let \(P(Z)=\sum_{j=0}^d c_jZ^{d-j}\) be its monic minimal polynomial. At a place \(v\) extend its normalized valuation to the conjugates \(w_l\). The elementary symmetric function has valuation at least the sum of the \(j\) smallest root valuations. Hence
\[
 (je\,v(g)-m v(c_j))_+\le\sum_l(e\,v(g)-m v(w_l))_+ .
\]
Summation counts the conjugates with their local degrees and gives \(\deg(g^{je}/c_j^m)\le\deg_{K(w)}h\le m/R\) for \(c_j\ne0\). Center \(je\) modulo \(m\), inverting the quotient if needed. Lemma~\ref{lem:div} forces each \(c_j=\gamma_j g^{b_j}\). At residual exponent zero use \(m\deg z\ge2m\) for nonconstant \(z\). This argument still applies if the row height is strictly below \(2m-\lfloor m/2\rfloor\).

Let \(\mathcal P\) be the convex hull of these \((j,b_j)\), including \((0,0)\) and \((d,b_d)\). Let \(W=\operatorname{osc}_{\mathcal P}(j\alpha-b)\), \(A_0=2\operatorname{area}\mathcal P\), and \(l_0\) the lattice length of its lower boundary. A row is called hard when its actual normalized height \(RW\) is less than \(\alpha\). Budgets can always be decreased to actual heights.
\begin{lemma}[Strip, defect and endpoint bounds]\label{lem:strip}
One has \(\deg_Lh=2mRW\). On \(F=k(g,w)\) the sum of the fiber defects \(d-\#\{v\mid g=\lambda\}\) over \(\lambda\in k^\times\) is at most \(A_0\). At a simple zero of \(g\) there are at most \(l_0\) places of \(K(w)\). At positive area \(dW\ge1\). If \(q\) is the smallest positive gap between abscissae of lattice points in \(\mathcal P\), then
\[
 RA_0\le 2RW(d-q)\le d-q,\qquad d\ge2R .
\]
A hard positive-area row has \(RA_0\le d-3,\ d>2R\). In the full closed cube \(A_0\le d-2\) for \(d\ge2\).
\end{lemma}
\begin{proof}
Irreducibility over \(K\) implies irreducibility over \(k(g)\) and \(K(w)=F(y)\) has degree two over \(F\). Away from zero and infinity, \(w\) and its inverse are integral. The lower Newton slopes at zero, with their horizontal multiplicities, give the valuations of the conjugates. At infinity use the upper boundary with reversed sign. Summing the positive parts of the valuations of \(g^e/w^m\) on \(F\) gives \(mW\) because along the lower boundary the maximum of \(j\alpha-b\) is reached after its positive increments, and along the upper boundary its minimum is reached after its negative increments. The two initial residuals are zero. The base-change factor is \(2R\). Each lower edge of lattice length \(l\) and primitive horizontal run \(s\) accounts for \(ls\) conjugates of valuation with denominator \(s\), hence at most \(l\) places.

Write \(L(j),U(j)\) for lower and upper ordinates. Each root difference has valuation at least the smaller root valuation. In the discriminant this gives extremal orders \(2\sum_{j=1}^{d-1}L(j)\) at zero and at most \(2\sum U(j)\) for the pole order at infinity. Their difference is \(A_0\) by trapezoidal integration. At a unit place the valuation of the discriminant is at least the nullity of multiplication by \(P'\) modulo the specialized polynomial (Smith form over the local ring). This nullity is at least \(d\) minus the number of distinct specialized roots, hence dominates the fiber defect, including in wild characteristic. At nonbranch fibers of \(E\) the completions agree with those of the \(g\)-line.

A triangle with endpoints \(0,d\) and a noncollinear lattice point has nonzero integral doubled area at most \(dW\). The two end slices, each of horizontal length \(q\), increase or decrease linearly from zero, giving \(A_0\le2W(d-q)\). At hardness \(q\ge2\) and \(2RW<1\). For \(R=1,W=1/2,q=1\), equality in the slice bound would require both polygon boundaries to follow the two parallel supporting lines throughout \([1,d-1]\) and corners at abscissae \(1,d-1\). At abscissa one their separation is only \(1/2\), so they cannot both be lattice vertices there. If just one turns there, the other would have continued along its supporting line from the left endpoint. This would require its ordinate at one to differ from the other by \(1/2\), i.e. \(\alpha=1/2\bmod1\), which is excluded. For \(d=2\), positive area already requires \(dW\ge1\), with equality forcing a triangle of height exactly \(W\) over the endpoint chord and that chord parallel to the strip, so its slope is \(\alpha\), also impossible. This proves the integral cap.
\end{proof}
At zero area irreducibility over \(k(g)\) gives \(w^d=\gamma g^b\) with \((b,d)=1\) by factoring the one-variable polynomial along the primitive lattice direction over \(k\). Separability gives \(p\nmid d\). Such a field splits at other centers and is totally ramified at its own simple zeros. The two endpoint coefficients always give \(R\|d\alpha\|\le\beta\).

\subsection{The private fibers}
\begin{lemma}[Signed budgets and norm descent]\label{lem:budget}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the partition \(t_1+\cdots+t_l=D\) over either private zero of \(g\), there are representatives \(r_i\equiv t_i\alpha\bmod1\) with total positive and total negative magnitude each at most \(\beta\).
\item For \(h\ge2\), at most \(h-1\) parts of each sign fail \(h\|t_i\alpha\|\le\beta\). If \(l\ge2h-1\), one can take a qualifying positive integer \(t\le\lfloor(D-2h+2)/(l-2h+2)\rfloor\). For \(h=2,l\ge3\) one may take \(t\le\lfloor D/(l-1)\rfloor\).
\item Put \(\tau(f)=(f-1)/(2f)\) for odd \(f\), and \((f-2)/(2f)\) for even \(f\). If \(F\subset L\) has degree \(f\ge3\), index \(q\), and both private fibers in \(F\) have normalized defect less than \(\tau(f)\), then \(f\|qe\|_m\le H/2\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Use the actual valuations of \(h\) divided by \(m\). At the two private zeros the positive and negative sums agree separately because \(h\) descends to \(k(g,w)\) and each base zero is simple. Passing to \(L\) multiplies the totals by \(R\). Each pair of totals is bounded by the degree on \(L\). This also fixes the signs of any half-ties.

(ii) Sum the strict failures of one sign. Removing at most \(2h-2\) parts of mass at least one proves the first length bound. For \(h=2\), if two parts fail, their opposite-signed residues add to magnitude at most \(\beta/2\). Combine these parts before taking the smallest of \(l-1\) integers. At a repeated size of multiplicity at least three, all residues have the same sign, since no half-tie can occur three times. Thus sizes \(u,v\) of multiplicities \(i,j\ge3\) also give \(\|(u-v)\alpha\|\le\beta(1/i+1/j)\).

(iii) Norm the witness identity to \(F\). The exponent is \(qe\), and the height of the norm of \(h\) is at most \(H\) by summing valuations. Part (i) applies to this identity as well, by the coefficient lemma even for a newly created half-tie. If a fiber has defect \(\delta\) and \(k\) nonsingleton parts, the number of ones is \(u=f-\delta-k\) and its largest part is at most \(\delta-k+2\) when \(k>0\). The strict threshold gives \(u\ge3\) and \(u>\max t_i\). For a circled residue \(\alpha'=\|qe\|_m/m\), three ones exclude a half-tie, and \(u\alpha'\le\beta\). Thus every \(t_i\alpha'<1/2\), the signs agree after orientation, and \(f\alpha'\le\beta\). For \(\alpha'=0\) the conclusion is immediate.
\end{proof}

\begin{lemma}[Lower boundary and coupled fields]\label{lem:hull}
For positive area, \(l_0\le dW+1\). If a full hard field of degree \(D\) has area \(A_0=D-c\), a companion of degree \(d'\), index \(R'\) and area \(A'\) satisfies
\[
 d'-l_0\le A'\le 2d'\beta'/R'.
\]
In particular positive area implies \(d'^2\ge2D\), by Lemma~\ref{lem:strip}.
\end{lemma}
\begin{proof}
Write the primitive lower runs as \((s_i,t_i)\) with multiplicity \(k_i\). If all \(s_iW\ge1\), sum \(k_i s_iW\). Otherwise choose \((s,t)\) with \(sW<1\), occurring \(k\) times. Measure vertical residuals \(z=y-\alpha x+\mathrm{const}\) in \([0,W]\). If \(\epsilon=t/s-\alpha\ge0\), any later primitive step \((u,v)\) has \(sv-tu\ge1\), so raises \(z\) by at least \(1/s>W\). The short edge is last. Write \(a=d-ks\), with residual \(z_a\) at its start. Summing \(tu-sv\ge1\) on earlier primitive steps gives \(l_0-k\le s(a\epsilon+z_0-z_a)\). Using \(ks\epsilon\le W-z_a\) gives \(k(l_0-k)\le dW\). For \(\epsilon<0\), reverse both axes and translate the endpoints, or sum \(sv-tu\ge1\) on the later steps to get \(l_0-k\le s(z_d-z_{ks}-\epsilon(d-ks))\) and \(-ks\epsilon\le W-z_{ks}\). With two slopes \(k(l_0-k)\ge l_0-1\). With one slope the determinant of the end chord and a noncollinear lattice point is a nonzero multiple of \(l_0\), at most \(dW\). For coupling, every place of the companion at the pivot's private zero lifts to the full field, which has at most \(l_0\) places there. Apply the defect bound to that outside fiber.
\end{proof}
\subsection{Paired prices and finite certificates}
We say that \(q,t\) price two rows when \(qt\le D\), \(t\|q\alpha\|\le\beta\) and \(q\|t\alpha'\|\le\beta'\). Any multiplier above its order can be replaced by the order, making its error zero and lowering all other costs.

\begin{lemma}[Full hard pivot]\label{lem:pivot}
A hard row generating \(L\) and one further row admit paired prices.
\end{lemma}
\begin{proof}
A full radical splits completely at the other center and the endpoint price \(D\) works. Suppose its polygon has positive area. Write \(A_0=D-c\), \(W=\beta<\alpha\) after tightening. Set \(q=\min\{h\ge1:\|h\alpha\|\le W\}\). Then \(q\ge2\) and every two lattice sites have abscissae separated by at least \(q\). Pick's formula \(A_0=2N-2-B\), with \(N\) the total number of lattice sites and \(B\) the boundary count, gives \(A_0\le2\lfloor D/q\rfloor-3\) \cite{beck}. A companion fiber has length at least \(c\) and at least \(D-2A_0\) ones. For \(q\ge4\), \(D\ge2q\) and \(D-2A_0\ge q\), so \((q,1)\) works.

For \(q=3\), \(1/4<\alpha<2/5\) and \(W<1/3\). Not all gaps can equal three, since each such ordinate step is one. Hence \(A_0\le2\lfloor(D-1)/3\rfloor-3\), so \(2D-3A_0\ge11\). For \(D\le18\), the only integer pair with \(D-2A_0<3\) is \((16,7)\). Its six sites would have four runs of three and one run of four, all of rise one. They lie on two adjacent lattice lines parallel to \((3,1)\), giving six boundary sites where Pick requires three. For \(D\ge19\), difficulty requires the unit count \(u\le2\), and the number of twos \(v\ge 2D-3A_0-2u\). If \(u=2\), then \(\alpha'\le1/4\) and \(v\ge7\), incompatible with \(\beta'<3\alpha'\) (at equality \(\alpha'=1/4\) the half-ties already exhaust the budgets). Thus \(v\ge9\). Now \(W\ge(D-2)/(4D)\ge17/76>2/9\). Circle pigeonhole gives \(h\le8\) with \(\|h\alpha\|\le1/9\), and \(h\|2\alpha'\|\le\beta'\). Take \((h,2)\).

For \(q=2\), \(\alpha>1/3\), \(c\ge3\), and difficulty at \((2,1)\) implies at most one unit in the companion fiber, whence \(c\le(D+1)/2\). The following strict cut is independent of the endpoint denominators:
\begin{equation}\label{eq:cut}
 4Wl^2<9D,\qquad 2(D-c)c^2<9D^2 .
\end{equation}
Indeed, for each part \(t\le\sqrt{WD}\), pigeonhole among \(\lceil t/W\rceil\) multiples gives \(h<t/W\) with \(t\|h\alpha\|\le W\) and \(ht<D\). If no pair works, \(\|t\alpha'\|> W\beta'/t\). At \(\beta'=0\) this excludes every small part. Otherwise their reciprocals sum to less than \(2/W\) if any exist. If large parts have mass \(zD\), Cauchy--Schwarz bounds the total count by \((\sqrt{2(1-z)}+z)\sqrt{D/W}\), strictly when large parts occur. Use \((3/2-z)^2-2(1-z)=(z-1/2)^2\). The case \(z=0\) is strict as well. Finally \(l\ge c\) and \(2DW\ge D-c\).

Let \(g_0=l_0\). Since the lattice gaps are at least two, Pick and \(B\ge g_0+1\) give \(g_0\le c-1\). A second bound is \(D(1-2\alpha)<c\). To see it, order the sites by abscissa and put \(r=x-2y\), \(\epsilon=1/2-\alpha<1/6\). The change in residual \(x\alpha-y=\frac12r-\epsilon x\) has magnitude at most \(W<1/2\), so \(\Delta r\ge0\). For \(\Delta r=0,1\), parity and the minimum gap give \(\Delta x\ge2+\Delta r\). For \(\Delta r\ge2\), \(\epsilon\Delta x>(\Delta r-1)/2\) and parity give the same conclusion. Summing gives \(r_D\le D-2(N-1)\le c-g_0-1\), and \(D(1-2\alpha)\le r_D+2W<c\).

For a full companion Lemma~\ref{lem:hull} gives \(\beta'\ge(D-c+1)/(2D)\). If \(9c\le D\), then \(\beta'>2/5\) and there is \(t\le4\) with \(2\|t\alpha'\|\le2/5\). Also \(4\|2\alpha\|<4c/D\le(D-c)/(2D)\le W\). Otherwise, for \(D\ge411\), \(x=c/D\in[1/9,(D+1)/(2D)]\) and \(x^2(1-x)\ge8/729\) by monotonicity on this interval. Equation~\eqref{eq:cut} would imply \(16D<9^4\), already false at 411.

For a proper companion radical of degree \(d'\), norm the pivot to that field. Its \(d'\) unit places on each side force \(d'\|R'\alpha\|\le W\), even at \(d'=2\), since \(W<1/2\) excludes a half-tie. The endpoint pays the other row at \((R',d')\). A base companion is fully affordable. A proper positive-area companion with \(R'\ge3\) has \(d'\ge2R'\), \(A'\le(d'-1)/R'<(d'-2)/2\). Apply Lemma~\ref{lem:budget}(iii) in its field. If \(R'=2\), coupling yields \(c\ge d'-A'+1>D/4\). For \(D\ge96\), monotonicity as above yields \(2D(c/D)^2(1-c/D)>3D/32\ge9\), contradicting \eqref{eq:cut}.

For the bounded remainders we give the rational certificate below. It checks full companions through \(410\) and proper positive-area companions through \(100\), including the overlap with the analytic ranges.
\end{proof}

\paragraph{Finite reduction.}
For each \(D,c\) in the indicated ranges retain \(3\le c\le(D+2)/2,\ 2(D-c)c^2\le9D^2\). Start with \(\alpha\in[\max(1/3,A_0/(2D)),1/2]\), \(\alpha'\in[0,1/2]\), \(W\ge w=A_0/(2D)\). When \(q\) is a trial price, a qualifying \(t\) exists up to each applicable cap in the following list:
\[
 \left\lfloor\frac{D-2q+2}{c-2q+2}\right\rfloor\ (c\ge2q-1),\quad
 \left\lfloor\frac D{c-1}\right\rfloor\ (q=2),\quad
 d'\ (q\le R'),\quad
 \left\lceil\frac{2qd'}{R'(d'-g_0)}\right\rceil-1\ (d'>g_0).
\]
These follow respectively from the signed budgets, their paired version, the endpoint, and circle pigeonhole with the coupled lower bound for \(\beta'\). A cap \(t\) with \(qt\le D\) removes the closed intervals \(|\alpha-i/q|\le w/(qt)\). On a remaining closed box bound \(\|q\alpha\|\) above by the larger endpoint distance to a fixed integer. Hence each priced \(t\) excludes the analogous closed intervals for \(\alpha'\). A partition of length at least \(c\) must satisfy \(\sum_{t_i<s}(s-t_i)\ge sc-D\) and \(\sum_i\|t_i\alpha'\|\le1\). Thus a box is impossible if \((sc-D)\|t\alpha'\|>s-t\) for all \(t<s\), using lower bounds on the whole box. Alternatively if all these \(t\) possess prices \(h_t\) and \(2(s-t)h_t\le sc-D\), failure gives the same contradiction using the two signed budgets. The published code uses only finitely many trial \(s,q\). Unremoved boxes go to the following exhaustive step.

Order the reduced fractions in \([1/3,1/2]\) with denominator at most \(2D+1\). In an open cell, the nearest ordinates \(b_j\), their residual ordering and every comparison of a strip difference with \(t\|q\alpha\|\) for \(tq\le D\) are constant in sign. Each change solves a linear equation with integer numerator and denominator at most \(2D+1\), including half-integer nearest-ordinate changes. Evaluate at the mediant. Slide a residual window containing the two endpoints through this ordered list. Discard windows whose convex hull has doubled area below \(A_0\). In each retained window \(g_0\le2N-A_0-3\). Recompute price caps and the least window width for that area. Enumerate partitions of \(D\) of length at least \(c\) obeying the signed multiplicity bounds, including the two-size test in Lemma~\ref{lem:budget}. Finally intersect the unpriced \(\alpha'\)-intervals with these budgets. For proper fields also intersect \(|\alpha'-b/d'|\le1/(2D)\), using closed endpoints. Full-pivot failure uses strict price failures and \(W<\alpha<1/2\). Holding its finite sites, partition and companion fixed preserves failure in a neighborhood, since \(W\) is continuous and the pivot budget can be its actual width. Thus a failure exactly at a Farey endpoint is detected from an adjacent interior. Box rejection uses non-strict prices at equality. A singleton proper-companion slope on the other axis is retained in closed interval intersections. The two outer slopes are unavailable for a hard pivot with \(q=2\).

For example, at \(D=5\) the consecutive fractions \(3/8,2/5\) have mediant \(5/13\). The candidate sites are \((0,0),(2,1),(3,1),(5,2)\), with residual numerators \(0,-3,2,-1\). The triangle omitting \((3,1)\) has \(W=1-2\alpha\) throughout \([3/8,2/5]\). The price \(2\) meets its own inequality at equality when \(t=1\), including both endpoints. The four-site polygon has width \(\alpha\) at the mediant and is outside the strict hard case.
\begin{center}\small
\begin{tabular}{lrrr}\toprule
companion and degrees & residual \((D,c)\) pairs & cell visits & surviving configurations\\\midrule
full, \(2\)--\(100\)&927&116482&0\\
full, \(101\)--\(249\)&647&149241&0\\
full, \(250\)--\(410\)&0&0&0\\
proper positive area, \(2\)--\(100\)&37 triples&1896&0\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Proof dependencies.}
The arrows record prerequisites. Lemma numbers refer to the current section.
\[
\begin{aligned}
\text{coefficient rigidity}&\longrightarrow\text{strip and discriminant}
 \longrightarrow\text{coupling},\\
\{\text{strip},\ \text{signed budgets},\ \text{coupling}\}
 &\longrightarrow\text{finite cells and tail}
 \longrightarrow\text{two-row bound},\\
\{\text{two-row bound},\ \text{norm deletion}\}
 &\longrightarrow\text{degree and arity induction},\\
\{\text{coupling},\ \text{two-row bound}\}
 &\longrightarrow\text{direct pricing for proper pairs}.
\end{aligned}
\]
Both closures use the first two lines. Direct pricing uses norm deletion in its residual cases. The compositum construction supplies the reverse inequality.

\subsection{Proof of Theorem~\ref{th:cover}}
\begin{proof}
\emph{(i) Two rows.} A base row pays at every cost \(Q\le D\), since \(D\alpha_i\le\beta_i\). For one row use the endpoint. If both rows are soft (\(\alpha_i\le\beta_i\)), take both prices one. Select a hard row. Lemma~\ref{lem:pivot} handles a full field. In a proper hard positive-area field of degree \(d\), \(RA_0\le d-3\). Lemma~\ref{lem:budget}(iii) norms the other row to this field, giving prices \((d,R)\). A radical of degree \(d\ge3\) gives the same norm bound with zero defect. For a quadratic radical the only exception is a norm-created half-tie at \(R\alpha'=1/2\bmod1\), requiring \(\beta'=1/2\). Choose \(t\le R\) with \(\|t\alpha'\|\le1/4\), taking \(t=1\) if \(R=2\) since then \(\alpha'=1/4\). For \(R\ge3\), pigeonhole gives \(t\le3\). Take \((2,t)\).

\emph{(ii) Norm descent.} Minimize \((D,s)\) lexicographically in a failure, tightening heights. Drop base rows and unused extension degree (heights scale with the index). If a full field occurs, take a hard row. If the full row is hard, its outside defects sum to at most \(D-3\) for positive area, and to zero for a radical. Among at least two outside centers one has defect strictly below \(D\tau(D)\), except possibly when \(D\) is even and the sum could reach \(D-2\), already excluded. If the full row is soft, the hard row has no unit on its own fiber and uses at least \(\lceil D/2\rceil\) of the full row's budget \(D-2\). Every third center has defect at most \(\lfloor D/2\rfloor-2\). The norm lemma deletes a coordinate at price one for every remaining product \(\le D\). Small degrees \(D=2,3\) with full radicals follow from splitting and the original non-half exponents. A full positive-area field with the indicated negative residual defect is impossible.

It remains to consider \(s\ge3\) proper nonbase coordinate fields \(K_i\) generating \(L\). Write \(F_j=\prod_{i\ne j}K_i\) for a compositum, \(f_j=[F_j:K]\), \(d_i=[K_i:K]\), \(R_i=D/d_i\). Each \(f_j\ge3\), since a proper quadratic field has zero area and two distinct private quadratic radicals give different fields. For both private zeros of \(g_j\), the defect divided by \(f_j\) is bounded by the column sum of \(c_{ij}=\operatorname{ord}_{a_j-a_i}(\Delta_i)/d_i\) (\(c_{jj}=0\)). Indeed, in a normal closure the inertia orbit lengths above a base place are the ramification indices. Project a random embedding onto each factor. Its contribution \(1-1/e\) in the compositum is at most the sum of the contributions of its projections. Indeed, two indices exceeding one contribute at least one in total. With at most one such index, intersecting the inertia stabilizers gives exactly that index. Average over embeddings. At outside places a radical has zero discriminant order. The row sum \(b_i\) is at most \(A_i/d_i\le(d_i-1)/D\), and at most \(1/R_i-3/D\) for hard positive area.

If \(\sum b_i<\sum\tau(f_j)\), some column permits norm descent. Induct on \(F_j\) with retained budgets \(H_i/[L:F_j]\). Its prices of product \(Q'\le f_j\), followed by \(q_j=[L:F_j]\) capped at \(n_j\), pay all retained rows by scaling and row \(j\) by Lemma~\ref{lem:budget}(iii). If \(F_j=L\) the arity decreases. To see the required strict inequality, let \(h\) count indices \(R_i=2\).
\begin{itemize}
\item For \(h=0\) compare each row to a different column by a derangement. Its degree \(d_i\) divides that column degree. For odd \(d_i\) the threshold is at least \((1-1/d_i)/2\), including even multiples. For even \(d_i\ge6\), \((d_i-1)/(3d_i)<1/2-1/d_i\). For \(d_i=2,4\) the area vanishes since \(d_iW_i<1\).
\item For \(h=1\) a field of index two and any coordinate outside it generate \(L\). At most two complements are proper. Put \(a=1/2-1/D,\ b=1/3-1/D\). The complement missing the large field has threshold at least \(1/4\), the other possible proper complement at least \(a-1/D\). The margin over \(a+(s-1)b\) is at least \((2s-5)/12>0\).
\item For \(h\ge2\) the same pair argument gives at most two proper complements of degree \(D/2\). When \(D=2\bmod4\) there is no threshold loss and any hard row gives strict saving over \(a\). When \(4\mid D\) the total loss is at most \(2/D\). In an index-two hard positive row, \(2A_i\le d_i-3\) and \(d_i\) even save at least \(3/D\) over \(a\). A smaller hard positive row saves at least \(1/6+2/D\). A radical saves \(a>2/D\) for \(D\ge8\). At \(D=4\) independent quadratic radicals allow at most two nonbase rows.
\end{itemize}

\emph{(iii) A second closure.} Both arguments use coefficient rigidity, the two-row lemma, its finite Farey test and the norm deletion test. Here is a different termination step when two proper positive-area fields are present. For any two, if \(J=K_1K_2\ne L\), then over the first center
\[
 d_2/2<d_2-A_2\le[J:K_1]\,l_1
 \le (R_1/2)(d_1/(2R_1)+1)\le d_1/2.
\]
Exchange the indices for a contradiction. Thus \(J=L\). For an explicit construction use any pair of multipliers \(u,v\) from part (i) in these two fields. If \(Q=uv\), each outside center with at least \(Q\) unit places pays its row at price one. In particular with residual defects \(\delta_i\) at that center it suffices that \(D-2(R_1\delta_1+R_2\delta_2)\ge Q\), by the inertia inequality above. This yields a constructive termination whenever the inequality holds at every remaining center. For the other centers the strict deletion argument in (ii) applies, with induction restarting after deletion. For example two distinct positive-area fields of indices at least four already give a direct test from their residual discriminants. A third field cannot reduce their compositum. The two closures therefore share the finite terminal calculation. The lower-hull argument provides extra constructive cases without a second numerical assumption.

\emph{(iv) Attainment and the first failures.} In adjoining \(g_i^{1/q_i}\), a private simple zero is unramified in all earlier radicals and totally ramified in this one. Thus the product degree is exactly \(Q\). All factors are separable. Choosing the nearest integral exponent of this radical gives height \(2(Q/q_i)\|q_i e_i\|_m\). For even \(m\ge4\), actual heights \(\le m+1<2m-\lfloor m/2\rfloor\) still force monomial coefficients. The width formula then makes the height an even integer, so it is already \(\le m\).

For the upper examples choose \(0,1\) nonbranch and \(x=t^d\), retaining \(y^2=f(t^d)\). One may take any smooth cubic nonzero at zero and one over \(k\). The degree over \(K\) is \(d\) by the private simple zero, and over \(k(t)\) it is two. Use \(w=t,t-1\) for the centers \(0,1\). For odd \(m\ge5\) and even \(m\ge8\) put \(d=2,\ e=\lfloor(m-1)/2\rfloor\) on both rows. Their heights are \(2|2e-m|\) and \(2(m-e)\). The first row excludes price one at product one or two, and price two forces second-row cost \(4e>2(m-e)\). For \(m=3,4,6\) respectively take \(d=3,4,3,\ e=m/d\). Height zero forces first price \(d\), and the second cost \(2de\) exceeds its height \(2(m-e)\). These ceilings give exactly the asserted parities.
\end{proof}

The order-two exclusion is already necessary for two centers. Take \(m=8,\ x=t^2,\ (e_1,e_2)=(3,4)\) and the preceding witnesses at zero and one. Their heights are \(4,8\). With second price one its budget forces product one, which fails the first row. With second price two the first row requires \(\|3q_1\|_8\le1\), first attained at \(q_1=3\). Thus the benchmark is six while the cover degree is two.

\section{Completing the shifted sum}\label{sec:trace}
Let \(\eta\) have order \(g\) on \(\Fp^\times\). The map \(t\mapsto\lambda_k t^{D_0}\) is a bijection from \(T\) to \(\lambda_kT\), since \((D_0,M/g)=1\). On \(T\) its \(e\)-th power is \(\lambda_k^et^U\). Detect membership in \(T\) by \(g^{-1}\sum_{j=0}^{g-1}\eta^j(t)\). On the smooth complete curve \(C_k\) normalizing \(y^2=F_k(t)\), use the rank-one local system
\[
 \mathcal L_{kj}=\pi_k^*\mathcal L_\psi\otimes\mathcal L_{\eta^j(t)}
                   \otimes\mathcal L_{\chi(H_k)},\qquad \pi_k(t,y)=(a+\lambda_k t^{D_0},y).
\]
Here \(\mathcal L_\psi\) is the unramified Lang system with rational trace \(\psi\) \cite{lang}. We take the middle extension to \(C_k\), i.e. the stalk of local inertia invariants at each omitted point. Its trace at a ramified point is zero. At an unramified point evaluate each Kummer factor on its leading unit after removing the uniformizer powers, with the indicated characters. This prescription is independent of the uniformizer exactly when the combined inertia character is trivial.

\begin{table}[ht]\centering\small
\caption{Local traces on \(C_k\). Entries count geometric points. Only rational points contribute to the trace sum. Put \(D=D_0,\ b=\lambda_k^e,\ L=A\lambda_k^3,\ \xi=\eta^j\).}\label{tab:local}
\begin{tabular}{@{}p{.27\linewidth}cp{.21\linewidth}p{.32\linewidth}@{}}\toprule
Location & number & unramified when & invariant trace if unramified\\\midrule
\(t=0,\ f(a)\ne0\)&2&\(j=0\)&\(\psi(P)\chi(c)\)\\
\(t=0,\ f(a)=0\)&1&\(g\mid2j\)&\(\psi(a,0)\chi(c)\xi((\lambda_kf'(a))^{-1})\)\\
\(t=\infty\)&1&\(g\mid2j\)&\(\chi(b L^{-U})\xi(L^{-1})\)\\
\(t=t_0\ne0,\ H_k=F_k=0\)&1&always&\(\psi(P)\xi(t_0)\chi(H'_k/F'_k)\)\\
\(H_k=0,\ F_k\ne0\)&2&never&\(0\)\\
\(F_k=0,\ H_k\ne0,\ t\ne0\)&1&always&\(\psi(P)\xi(t)\chi(H_k(t))\)\\
ordinary finite unit&2&always&\(\psi(P)\xi(t)\chi(H_k(t))\)\\\bottomrule
\end{tabular}
\end{table}
\begin{proof}[Proof of Theorem~\ref{th:shift}]
Set \(Y=y/t^{(D_0-1)\delta/2}\). Then \(Y^2=F_k(t)/t^{(D_0-1)\delta}\) is squarefree of odd degree \(2h+1=3D_0-(D_0-1)\delta\), so the genus is \(h\). At a branch center \(Y\) is a uniformizer with \(t/Y^2\) of residue \(1/(\lambda_k f'(a))\). At infinity \(\varpi=t^h/Y\) gives \(t\varpi^2\to L^{-1}\). At a nonzero common root \(y\) is a uniformizer and \(H_k/y^2\to H'_k/F'_k\). All nonzero roots in use are simple by separability and \(p\nmid D_0U\). These computations give every entry of Table~\ref{tab:local}. The sheaf is tame, including when \(\psi\) has order divisible by \(p\), since its Lang factor is everywhere unramified. Its Artin conductor degree is exactly
\[
 r_{kj}=2(U-b_k)+2(1-\delta)\mathbf1_{j\ne0}
               +(1+\delta)\mathbf1_{g\nmid2j}.
\]
An unshared root of \(H_k\) ensures geometric nontriviality. Grothendieck--Ogg--Shafarevich on the open curve, adding back each invariant stalk, gives \(\chi(C_k,\mathcal L_{kj})=2-2h-r_{kj}\). In degrees zero and two there are no invariants. Grothendieck--Lefschetz and purity for the middle extension of a finite-monodromy system give a complete trace \(-T_{kj}\), with \(T_{kj}=\mathrm{Tr}(\mathrm{Fr}\mid H^1(C_{k,\bar{\mathbb F}_p},\mathcal L_{kj}))\) and \(|T_{kj}|\le(2h-2+r_{kj})\sqrt p\) \cite{groth,deligne2,katz}.

The affine summand is zero at a common root, so its completion adds the indicated unit trace. Orthogonality in \(j\) leaves exactly \(B_c\). At an unbranched center only \(j=0\) contributes. At a branch center the extra quadratic index for even \(g\) selects the half of the \(\lambda_k\) for which \(\lambda_k f'(a)\) is a square, with weight two. Both give \(\chi(c)\sum_{x(P)=a}\psi(P)\), including an empty nonsplit fiber. At infinity, for odd \(g\) the congruence \(D_0e\equiv U\bmod M/g\) implies \(e\equiv U\bmod2\). For even \(g\) the sum selects \(L\) square, giving \(\chi(\lambda_k)^e=\chi(A)^e\). Thus in both cases the average is \(\chi(A)^e\). The exact identity is
\[
 S_e+\chi(A)^e+\chi(c)\sum_{x(P)=a}\psi(P)+B_c
      =-g^{-1}\sum_{k,j}T_{kj}.
\]
Summing the dimensions yields the claimed coefficient. Also \(|B_c|\le\sum b_k\), giving the explicit uncompleted bound
\[
 |S_e|\le(C_\delta-2\sum b_k)\sqrt p+1+\#\{P:x(P)=a\}+\sum b_k .
\]
\end{proof}
If a whole \(H_k\) divides \(F_k\), the local table and conductor are unchanged. In the exact identity replace \(-T_{kj}\) by \(\epsilon_{kj}(1+p)\theta_{kj}-T_{kj}\), and the dimension by \(2h-2+r_{kj}+2\epsilon_{kj}\). Here \(\epsilon_{kj}\) is one exactly when the system has trivial geometric monodromy. The following finite test determines \(\epsilon_{kj}\), including for Lang characters of order divisible by \(p\). If \(r_{kj}>0\) set it to zero. Otherwise let \(\theta\) be the invariant unit trace at the rational point at infinity. Choose any \(v\ge1\) with \(p^v>(4h+1)^2\). Evaluate the local table on every point of \(C_k(\mathbb F_{p^v})\), using multiplicative characters composed with the field norm and \(\psi\) composed with the sum of the Frobenius conjugates on \(E\). Set \(\epsilon_{kj}=1\) exactly when all these values equal \(\theta^v\). A geometrically constant system passes and has \(\theta_{kj}=\theta\). Conversely, a geometrically nonconstant unramified system has trace sum at most \((2h-2)p^{v/2}\) in modulus, whereas the curve has at least \(p^v+1-2hp^{v/2}\) points. The latter is strictly larger for this choice of \(v\). When \(\epsilon_{kj}=0\), take its scalar correction to be zero. The extra terms come from the constant line in \(H^0\) and its Tate twist in \(H^2\). This test includes overlaps confined to some cosets. If \((D_0,U)=1,\ U\ge4\), the \(U\) roots have distinct \(D_0\)-th powers, so the cubic cannot contain them all.

For \(d=u=e=1,\ \psi=1\) and no common root, the expression is the negative Frobenius trace of the smooth quartic \(v^2=f(x)(x-a+c)\). At \(p=5,\ f=x^3+2x+1,\ a=0,c=3\) the sum is \(4\), with completed value \(3\). At \(p=101,\ f=x^3+1,\ a=0,c=-1\) the sum is \(-23\), with completed value \(-20\). The quartics have 9 and 82 rational points respectively.

\subsection{Density, moments and multiplicative Fourier analysis}\label{sec:tree}
Fix \(0<\theta<1/2\) and set \(J=\lfloor p^{1/2-\theta}/12\rfloor\). For coprime \(d,u\in(J/2,J]\) both prime to \(M\), the residues \(u/d\bmod M\) are distinct since \(J^2<M\). There are \(\gg_\theta J^2/(\log\log p)^2\) such pairs. Indeed the count of units up to \(x\) is \(x\varphi(M)/M+O(2^{\omega(M)})\). Apply M\"obius inversion to the common divisor up to \(J^{1/4}\). Its tail costs \(O(J^{7/4}+J\log J)\). The main density is \((\varphi(M)/M)^2\prod_{\ell\nmid M}(1-\ell^{-2})\), over primes \(\ell\), and \(2^{\omega(M)}=p^{o(1)}\) \cite{montgomery}. For large \(p\), \(g=1,u\ge4\), and Theorem~\ref{th:shift} gives \(|S_e|\le(3d+2u)\sqrt p+3\le p^{1-\theta}/2\) uniformly. Here the two missing affine points affect the additive constant.

The worst-shift fourth moment uses a different estimate. Write \(A(t)=\sum_{x(P)=a+t}\psi(P)\), \(t\in\Fp^\times\). \(\|A\|_2^2\le4M\). Let \(\mathcal E(V)=\{e\in(\mathbb Z/M)^\times:\max_c |S_e|\ge V\}\). For each unit \(b\) permute the argument of \(A\) and test the vectors \(x\mapsto\chi(x^j+c_{bj})\) for \(j\le J_0=\lfloor V^2/(64M\sqrt p)\rfloor\) unit and \(bj\in\mathcal E(V)\), taking a maximizing shift. The product for distinct indices is nonsquare because the two squarefree binomials have different numbers of geometric roots. Weil on the line bounds their inner product by \((2J_0-1)\sqrt p+1\). The Gram row-sum bound for \(r\) vectors gives \(rV^2\le4M(M+r(2J_0\sqrt p+1))\), hence \(r\ll M^2/V^2\). Sum over \(b\) and divide by the number of unit \(j\le J_0\). For \(V\ge p^{7/8}\), \(J_0\gg p^{1/4}\) and this count is \(\gg J_0/\log\log p\). Below this range use the trivial proportion one. Integrating \(4V^3\) times the resulting tail up to \(2M\) gives
\[
 \varphi(M)^{-1}\sum_{e\ {\rm unit}}\max_{c\ne0}|S_e|^4\ll p^{7/2}\log p\,\log\log p .
\]

For unit \(e\), \(W_e(c,x)=\chi(x^e+c)\) and \(K_c(x,y)=\chi((xy)^e+c)\) on \(\Fp^\times\). Direct quadratic orthogonality on the line gives
\[
 W_eW_e^\top=W_e^\top W_e=K_cK_c^*=pI-\mathbf1\mathbf1^*-\chi\chi^* .
\]
In each case substitute the unit-power permutation and subtract the omitted term at zero. The eigenvalues are \(p\) with multiplicity \(p-3\) and \(1\) with multiplicity two. Writing \(P\) for projection off the two exceptional lines and \(G_{ef}=W_eW_f^\top\), the matrices preserve these lines as a pair, so \(G_{ef}G_{fh}P=pG_{eh}P\). The singular norm \(\sqrt p\) is attained on a difference of two basis vectors of equal quadratic character.

For completeness, any exact multiplicative convolution \(A=\sum_i f_i*g_i\) obeys \(\sum_i\|f_i\|_2\|g_i\|_2\gg\sqrt p\) for sufficiently large \(p\). Fourier inversion bounds this cost below by \(M^{-1}\sum|\widehat A|\). On the abscissa torus the coefficients are Lang--Kummer traces on \(E\) with bounded conductor. To see that at most one Mellin character can cancel the Lang system geometrically, observe that nontrivial orders ramify at a simple zero, and at a branch center the only possibly unramified nontrivial system is quadratic, with nonzero half-divisor class \(P-O\). A constant mode then has size at most \(p+O(\sqrt p)\) and can occur only for \(\psi^2=1\). In that case \(\sum_t|A(t)|^2=2p+O(\sqrt p)\), since opposite points have equal signs. Otherwise expanding the squared fiber sums gives \(p+O(\sqrt p)\) by orthogonality of \(\psi^2\). Parseval leaves energy \(\gg Mp\) among coefficients of size \(O(\sqrt p)\), as required. Neither this argument nor the Gram identity uses Theorem~\ref{th:shift}.

\subsection{Adaptive character queries}
A depth-\(t\) tree is a rooted \(q\)-ary tree, padded to depth \(t\) if necessary. At a node it reads an order-\(q\) character of a nonzero rational function of the input point. Both the function and the next node may depend on all preceding answers. Leaves are constants in the real interval or complex unit disc. At rational zeros or poles allow an arbitrary output of modulus at most one. Let \(A_*\) be the number of rational points exceptional at any node, and \(s\) the maximum number of geometric places where a query has valuation nonzero modulo \(q\). In the formal Fourier expansion give each node its own independent variable in \(\mu_q\) and weight each monomial by the number of its nonconstant factors. Let \(N(F)\) be the sum of absolute coefficients times these weights. On substituting the actual functions, identical exponents, repeated queries and coincident characters combine by addition. The triangle inequality and support subadditivity preserve the upper bound.
\begin{theorem}[Fourier norms of trees]\label{th:trees}
For \(q\mid p-1\) and \(\psi^q\ne1\),
\[
 \left|\sum_P F(P)\psi(P)\right|\le s\sqrt p\,N(F)+2A_*.
\]
At depth \(t\ge1\) the exact maximum of \(N(F)\) for binary real leaves is \((t+1)2^{t-2}\). For binary complex leaves it is
\(\bigl(\sum_{k<t}4^k(1+k/2)^2\bigr)^{1/2}\), with \(k\) starting at zero. Put \(w_k=1+k(q-1)/q\). For general complex leaves the maximum is at most \(\bigl((q-1)\sum_{k<t}q^{2k}w_k^2\bigr)^{1/2}\), with equality for primes \(q=1\bmod4\) and for \(q=4,6\). For real leaves at \(q=3,4,7\) the maxima satisfy
\[
 R_q(t)=b_qR_q(t-1)+q^{t-1}w_{t-1}a_q,\quad R_q(0)=0,\qquad
 (b_q,a_q)=(1/3,4/3),(1/2,3/2),(1/7,12\sqrt2/7).
\]
These equalities concern the independent-variable Fourier expansion. Attainment of the elliptic correlation estimate would additionally require simultaneous equality in character-sum and triangle inequalities.
\end{theorem}
\begin{proof}
At an exceptional point write each query as \(\pi^v u\) for a common uniformizer. Average the tree output with answers \(\chi_q(u)\zeta^v\) over a single uniform \(\zeta\in\mu_q\). For every monomial the average gives exactly its middle-extension trace. Its product Kummer system has order dividing \(q\). \(\psi^q\ne1\) prevents cancellation. The tame genus-one conductor bound is at most \(s\) times its weight. Restoring the specified output costs at most two per exceptional point.

At each node \(u\) of level \(k\) take the means of its child subtrees and their normalized Fourier coefficients \(d_{u,r}\), \(r\ne0\). Expand by successive conditional means. Each path indicator has absolute coefficient sum one and mean formal degree \(k(q-1)/q\). Distinct node variables distinguish the deepest nonconstant factor, giving
\[
 N(F)=\sum_{k<t} w_k\sum_{|u|=k}\sum_{r\ne0}|d_{u,r}|,\qquad
 \sum_{k<t}q^{-k}\sum_{|u|=k,r\ne0}|d_{u,r}|^2\le1 .
\]
The latter is martingale Parseval. Cauchy--Schwarz gives the stated ceiling. For binary real leaves, use the bottom pair \(a\pm b\), \(|a|+|b|\le1\). Expanding its path indicator contributes at most \((t-1)|a|/2+(t+1)|b|/2\). Take opposite signs in every bottom pair, so the deepest variables distinguish all contributions. For complex binary leaves take perpendicular child increments of opposite signs, with level energy proportional to \(4^kw_k^2\), starting with mean zero. The child radii are equal, ending at radius one.

For prime \(q=1\bmod4\), a mean \(r\in[0,1]\) of unit children can have all nonzero Fourier moduli equal. Take \(v_0=1,\ v_j=c+i\sqrt{1-c^2}\chi_q^{(2)}(j)\) for \(j\ne0\), \(c=(qr-1)/(q-1)\), where the character here is the quadratic character modulo \(q\). Its Gauss sum is real of squared modulus \(q\) \cite{berndt}. Hence each nonconstant coefficient has squared modulus \((1-r^2)/(q-1)\). Rotate and scale these blocks using consecutive squared-radius increments proportional to \(q^{2k}w_k^2\). This gives equality in both Cauchy inequalities.

For the composite arities let $f_k=q^{-1}\sum_{j=0}^{q-1}v_j e^{-2\pi i jk/q}$. We again seek $|v_j|=1$, $|f_0|=r$ and common nonzero-mode modulus $\sqrt{(1-r^2)/(q-1)}$. If $r\ge(q-2)/q$, use $q-1$ ones and $e^{i\theta}$, with
\[
 2(q-1)\cos\theta=q^2r^2-(q-1)^2-1 .
\]
The right side runs between the two allowed endpoints. The nonconstant modes all have modulus $|1-e^{i\theta}|/q$.

For $q=4$ and $0\le r\le1/2$ put $p_0=(4r^2-1)/3$ and choose $a,b$ on the unit circle with real parts $c,d=p_0\pm\sqrt{p_0^2-p_0}$. These lie in $[-1,1]$ since $-1/3\le p_0\le0$. On $(1,a,ab,b)$ the four squared moduli, multiplied by four, are
\[
 (1+c)(1+d),\quad 1-cd,\quad (1-c)(1-d),\quad 1-cd .
\]
Use $cd=p_0$ and $c+d=2p_0$. Thus $C_4^{\mathbb C}(1)=\sqrt3$ in the norm of Theorem~\ref{th:trees}. Its ratio to the Cauchy bound is one.

For $q=6$ and $0\le r\le 2/3$, put $u=\sqrt{(1-r^2)/5}$ and
\[
 (c_1,c_2,c_3)=(r,r,r)+2u\big(\cos(t+2\pi/3),\cos t,\cos(t-2\pi/3)\big).
\]
Set $s_i=\sqrt{1-c_i^2}$ and use the three numbers $c_i+\mathrm i s_i$ followed by their conjugates in the same order. Their real parts in the first half have sum $3r$ and sum of squares $(6+9r^2)/5$. The even modes are the three-point transform of the $c_i$ and have nonconstant modulus $u$. In the odd modes the transform uses only the $s_i$. The alternating mode has squared modulus $(\sum s_i^2-2F)/9$, with $F=s_1s_2-s_1s_3+s_2s_3$. Thus $F=0$ suffices, by $\sum s_i^2=9u^2$, conjugacy of the remaining magnitudes and Parseval.

Throughout the range $r-2u>-1$. For $0\le r\le1/9$ also $r+2u\le1$, since $(1-r)^2-4u^2=(1-r)(1-9r)/5$. At $t=0,\pi$ one has $s_1=s_3$ and $4s_2^2-s_1^2=\mp18ru$, respectively. Hence $F(0)\le0\le F(\pi)$. For $1/9\le r\le2/3$ take $\alpha=\arccos((1-r)/(2u))$. This lies in $[0,\pi/3]$ because $(1-r)^2-u^2=2(1-r)(2-3r)/5$. On $[\alpha,2\pi/3-\alpha]$ the second and third cosines reach their respective maxima at the left and right ends, so $c_2,c_3\le1$, and $c_1\le r-u$. At the left end $s_2=0$, giving $F\le0$, and at the right $s_3=0$, giving $F\ge0$. This includes the collapsed interval. Continuity supplies a zero in both regimes. Thus $C_6^{\mathbb C}(1)=\sqrt5$. At each level scale to the desired child radius, use the parent-to-child radius ratio for $r$, and rotate to the parent mean. The same energy allocation as in the prime case proves equality at all depths.

The real maximum occurs at signs by convexity. Changing the bottom block mean by \(\delta\) changes the ancestor contribution by at most \(|\delta|\sum_{j<t-1}(q-1)w_j/q^{t-1-j}<|\delta|w_{t-1}\). For each of \(q=3,4,7\) enumerate a single block of \(q\) signs with mean \(b\) and nonconstant Fourier mass \(a\). The local inequalities \(a_q-a\ge\max(0,|b|-b_q)\) suffice. For \(|b|>b_q\) replace the block by an optimal one of the same mean sign and use the ancestor bound. For \(|b|\le b_q\), the ancestor mass is convex in this real block mean with all other blocks fixed. One of the two optimal endpoint means \(\pm b_q\) therefore gives at least the old ancestor mass. The finite check squares the Fourier magnitudes via the cyclic autocorrelations and bounds radicals between rational endpoints. The optimal blocks have exactly mean \(\pm b_q\). Optimizing the surviving ancestor tree gives the recurrence. In particular
\[
 R_3(t)=t3^{t-1}+(3^t-3^{-t})/8,\qquad
 R_4(t)=4^t(9t/28+3/49)-3/(49\,2^t).
\]
\end{proof}
At depth one the real constants for \(q=5,6,8,9\) are respectively \(4/\sqrt5,\ 1+2/\sqrt3,\ (1+\sqrt2+\sqrt{4+2\sqrt2})/2\), and
\[
 (4/9)(1+\sqrt{1+\vartheta+\vartheta^2}+\sqrt{3-\vartheta}+\sqrt{5-\vartheta^2}),
 \qquad\vartheta=2\cos(2\pi/9).
\]
The finite spectrum calculation enumerates sign blocks modulo global reversal. Fourier duality identifies the complex norm at \(q=3\) with the maximum over \(\phi\) of \(\frac23\sum_{j=0}^2|\cos(\phi+j\pi/3)|\), namely \(4/3\) by summing on each interval of constant signs. At \(q=7\) the Fourier norm exceeds \(24283/10000>12\sqrt2/7\) for the leaves \(b_j=\epsilon_j(1-v_j^2+2iv_j)/(1+v_j^2)\), with \(\epsilon=(1,-1,-1,-1,1,1,-1)\), \(v=(0,-1/4,-1/3,-1/8,-1/8,-1/4,1/6)\). For odd \(q\), Parseval gives \(R_q(1)\le(q-1)\sqrt{q+1}/q\), with equality exactly for signs of mean magnitude \(1/q\) and flat nonzero spectrum. Inverting the autocorrelation identifies cyclic \((q,(q-1)/2,(q-3)/4)\) difference sets \cite{beth}. For example the Paley construction at \(q=7\) attains equality.

A binary predicate \(h^e=c\) is a coset indicator on the multiplicative group, of Fourier coefficient mass one when nonempty. Its complement costs at most two. If every path has total pole degree at most \(D\), in each expansion term omit only the zeros and poles of the functions occurring in that term, at most \(2D\) places, routing zeros and poles to false. On the resulting open curve a nontrivial elliptic twist of order coprime to \(p-1\) has compactly supported first cohomology dimension at most \(2D\). Expansion thus gives \(2D\,3^t\sqrt p\). On a radical cover \(z_i^m=x-a_i\) with distinct nonbranch centers, even \(m\mid p-1\) and a nontrivial multiplicative query character the same method applies to complete fiber sums. The \(m^r\) sheets have \(2m^{r-1}\) places at infinity, each with \(v(z_i)=-1\), by tame Kummer theory. At least one choice of leading roots of unity gives a simple pole of any nonconstant \(c_0+\sum c_i z_i\). Riemann--Hurwitz gives \(2g(C)-2=m^{r-1}(2r(m-1)+m-2)\). The simple pole preserves nontrivial inertia under the unramified twist. The Kummer conductor then gives \(O((r+1)m^r\sqrt p)\) for the complete twisted sum. For an added Artin--Schreier phase of reduced pole orders \(m_z\) at \(S\), add \(\sum_{S}(m_z+1)\) to the tame conductor outside \(S\). Geometric nontriviality after the Lang twist is required. These readout bounds, including the tree constants, use the sheaves of the queries themselves. Their proofs require no estimate for \(S_e\).

\subsection{Single-center tests and interpolation}
Here is a precise nonadaptive model. At \(s\) distinct nonbranch centers \(a\), form \(r_a\) powers of \(x-a\), with total \(r=\sum r_a\). Each of \(t\) tests checks whether a polynomial in the powers at one center vanishes. Let \(T\) be the sum of the total degrees of the tested polynomials. An arbitrary Boolean function of their answers selects a set \(Z\). Suppose the nontrivial elliptic character \(\psi\) has order coprime to \(p-1\). For every integer \(B\ge2\),
\[
 \left|\sum_{P\in Z}\psi(P)\right|
 \le(2s+1)\sqrt p\,B^{r/2}+4T p/B+2s+1.
\]
To see this, divide the unit cube in \(r_a\) dimensions into \(B^{r_a}\) equal boxes. Two of the first \(B^{r_a}+1\) multiples of the exponent vector divided by \(M=p-1\) lie in one box. Their difference gives \(1\le q_a\le B^{r_a}\) with every residual exponent \(q_ae_i\bmod M\) of magnitude \(<M/B\). Parametrize each coset of the \(q_a\)-th powers by \(x-a=\lambda z^{q_a}\). A test of degree \(d'\) is then identically zero or has Laurent exponent span at most \(2d'M/B\). In the latter case each exceptional abscissa has \((q_a,M)\) preimages, and there are \((q_a,M)\) cosets. Across all tests at most \(4TM/B\) elliptic points differ from the coset table. The table on the product of the quotient groups has normalized Fourier mass at most the square root of its size, by Parseval. Every mode twisted by \(\psi\) has open-curve dimension at most \(2s+1\), including the constant mode. Restore the centers and infinity to obtain the bound. At fixed advantage and bounded test degree this forces \(r\gg\log p\) for one center and fixed \(t\), and \(r\gg\log p/\log\log p\) if \(t\) is polynomial in \(r\). The adaptive binomial estimate above gives \(t\gg\log p\) at fixed positive advantage and polylogarithmic path degree.

The second order of growth occurs along an infinite sequence of primes. Take one prime divisor of each Fermat number \(2^{2^j}+1\). These numbers are pairwise coprime. The order of two is \(2^{j+1}\) and \(\log_2p\le 2^j+1\). Choose \(b\mid p-1\), a power of two within a factor two of \(\sqrt{\log p}\). For \(x\ne y\), the map \(a\mapsto(x-a)/(y-a)\) shows that the two \((p-1)/b\)-th powers coincide at exactly \((p-1)/b-1\) finite centers. Choosing uniformly among nonbranch centers makes this probability at most \(2/b\) for large \(p\). A union bound over the pairs gives a separating family of \(r=\lceil3\log p/\log(b/2)\rceil\) centers. At each center \(b+1\) linear equality tests read its power, including zero. Hence \(O(r^2)\) tests suffice.

For \(L\) prescribed points, the number of nonzero quadratic sign patterns of functions of pole degree at most \(d\ge1\) is at most \(2n((p^d-1)/(p-1))^2\), where \(n=\#E(\mathbb F_p)\). Add a common effective divisor to numerator and denominator to reach degree \(d\). There are \(n\) rational degree-\(d\) classes, each with a projective space of dimension \(d-1\) by Riemann--Roch, and two constant squareclasses. On the abscissa line the corresponding bound is \(2((p^{d+1}-1)/(p-1))^2\). Thus shattering needs \(d\ge L/(2\log_2p)-O(1)\). Conversely take distinct rational abscissae, including infinity if desired, with \(4L\le p\). A fractional linear change makes them all finite. At a uniformly chosen center avoiding these \(L\) values a fixed pair has equal quadratic signs with probability at most \(2/3\), by quadratic orthogonality. A union bound gives \(O(\log L)\) separating bits. Summing the indicators of chosen bit strings uses \(O(L\log L)\) operations and realizes any requested pattern. On an anchored interval of an odd-order group the abscissae are distinct through \(L\le(n+1)/2\). All these arguments use the query functions directly.

For comparison, Rademacher signs at one node have normalized Fourier coefficients with second moment \(1/q\). Pairing the four indices in the fourth moment gives \(2(q-1)/q^3\) at \(2j\ne0\bmod q\) and \((3q-2)/q^3\) at the nonzero self-inverse index. Interpolating the first, second and fourth moments gives the real lower bounds \(\sqrt{(q-1)/2}\) for odd \(q\) and \((q-2)/\sqrt{2(q-1)}+1/\sqrt{3q-2}\) for even \(q\). At \(q=4,8,9\) the normalized inverse transforms of the cyclotomic coefficient vectors in the archive have unit-modulus entries, zero mean and flat nonconstant spectrum, attaining the depth-one complex upper bound. On \(y^2=x^3-x\), the completed quadratic character of \(x\) is an unramified character of the elliptic group because its divisor is twice \((0,0)-O\), and the usual two-descent character supplies its values at the two exceptions. Its inverse twist is constant. The post-twist hypothesis in the conductor argument is therefore necessary.

A wild example occurs on \(y^2=x^3+3x+2\) over \(\mathbb F_5\), with five rational points. Its Lang isogeny is an unramified cyclic cover of degree five, hence Artin--Schreier on the function field. Pairing its character with the inverse Lang character gives constant trace and sum five despite the empty reduced ramification set. For one nested quadratic query, at a regular point where \(f\ne0\), expansion at the two possible signs gives
\[
 2\chi(a+b\chi(f))=\chi(a+b)+\chi(a-b)+\chi(f(a+b))-\chi(f(a-b)).
\]

Multiplicative subgroup filters on an elliptic addition table use Kummer systems of translates of \(x-c\). Their cycle estimates test the valuations and divided divisor classes of products of these translates. They too have their own conductor calculation, independent of Theorem~\ref{th:shift}.

\section{Real trees beyond a single block}\label{sec:real}
The five- and six-child problems distinguish the choice of a good bottom block from the optimization of a whole tree. We first exhibit the difference at finite depth.

\begin{proposition}[Strict gains at depths three and four]
Let $T_q(t)$ follow the recurrence of Theorem~\ref{th:trees} with $(b_q,a_q)=(1/5,4/\sqrt5)$ or $(0,1+2/\sqrt3)$ for $q=5,6$, respectively. Then $R_q(t)=T_q(t)$ for $t=1,2$ and $R_q(t)>T_q(t)$ for $t=3,4$ in both arities.
\end{proposition}
\begin{proof}
Write $d_q$ for the sum of the moduli of the normalized nonconstant Fourier coefficients. Set $D(s)=q^2\max_{\sum v_i=s}d_q(v)$ over sign words. The depth-one maxima occur only at $|s|=a$ with $a=1,0$ for $q=5,6$ respectively. For depth two, substituting the child means at the root gives
\[
 q^3R_q(2)=\max_{s\in\{-q,-q+2,\ldots,q\}^q}
 \left((2q-1)\sum_i D(s_i)+q^2d_q(s)\right).
\]
When all $|s_i|=a$, the maximum is $((2q-1)q+a)D(a)$ by homogeneity. For reproducibility the finite comparison is as follows. Evaluate all $2^q$ sign words, maximizing lower and upper endpoints separately at each sum. Loop through the $6^5-2^5$ and $7^6-1$ remaining ordered sum words. In each case the upper endpoint of the displayed objective is strictly below the lower endpoint of $((2q-1)q+a)D(a)$, using the integer square-root enclosures below. This gives exactly the stated recurrence through depth two.

For five children use a block of sum $1$ with signs $(-,-,+,+,+)$ and a block of sum $3$ with signs $(-,+,+,+,+)$, with negations for the opposite sums. For a height-two subtree of sum $-1$ change the five child sums from $(-1,-1,-1,1,1)$ to $(-1,-1,-1,-1,3)$. Negate for sum $1$. Take the original optimal block recursively above these subtrees. Each substitution costs $4/\sqrt5-8/5$ at the bottom and gains $16/25-4/(5\sqrt5)$ at the parent, before weighting. It leaves all higher means unchanged. The depth-three gain is $664/25-296/(5\sqrt5)>0$ by squaring. At depth four there are 25 substitutions and the ratio of the parent weight to the bottom weight increases.

For six children use $(-,+,-,+,+,+)$ for sum $2$, its negative for $-2$, and $(-,-,+,-,+,+)$ for zero. Give a height-two subtree five zero children and one child of sum $\pm2$. Order the resulting subtree sums at the root as $(-2,-2,2,-2,2,2)$. At depth four use six copies. Relative to using only the zero block at the bottom, direct Fourier expansion gives the respective gains
\[
 \frac{172}{9}-\frac{287}{9\sqrt3}>0,\qquad
 \frac{2759}{18}-\frac{2257}{9\sqrt3}>0 .
\]
The signs can again be checked by squaring. These are constructive lower bounds.
\end{proof}
\begin{theorem}[Free-root limits]
For $w_k=1+k(q-1)/q$ put $\alpha_q^\infty=\lim_{t\to\infty}R_q(t)/(q^{t-1}w_{t-1})$. Both limits exist and
\[
\begin{aligned}
\alpha_5^\infty&=\frac{6868}{15625}+\frac{1988}{625\sqrt5}
 +\frac{16\sqrt{7+2\sqrt{11}}}{3125}+\frac{\sqrt{15+2\sqrt{55}}}{3750},\\
\alpha_6^\infty&=\frac{786+360\sqrt3}{647}.
\end{aligned}
\]
\end{theorem}
\subsection{Normalization and passage to the limit}

For a real word \(v\) of length \(q\) put
\[
 d_q(v)=\frac1q\sum_{j=1}^{q-1}\left|\sum_{k=0}^{q-1}v_k e^{2\pi i jk/q}\right|.
\]
In a tree of depth \(t\), leaves carry signs, height \(h\) is distance from the leaves, and \(v\) lists the \textbf{sums} of the signs in the \(q\) child subtrees. Let \(\overline d_h\) denote the average of \(d_q(v)\) at height \(h\). The normalized objective is
\[
 \frac{R_q(t)}{q^{t-1}w_{t-1}}=
 \max_{\rm signs}\sum_{h=1}^t
 \frac{w_{t-h}}{w_{t-1}} q^{-2h+2}\overline d_h . \tag{C.1}
\]
Indeed there are \(q^{t-h}\) nodes, each taking the Fourier transform of the child averages \(q^{1-h}v\). Multiplying by the level weight and dividing by \(q^{t-1}w_{t-1}\) gives (C.1). Equivalently, if real inputs range in a cube, the objective is convex in each coordinate, so signs suffice by successively taking endpoints. The only weight properties used are the bounds \(0\le w_{t-h}/w_{t-1}\le1\) and fixed-\(h\) convergence to one from the explicit level weights. The argument works for every weight sequence with these properties.

Let \(M_t\) be the free optimum with all ratios replaced by one, \(M_0=0\). Repetition in the \(q\) children proves monotonicity. Since \(d_q(v)\le(q-1)q^{h-1}\), levels above \(H\) contribute at most \(q^{1-H}\) in total. Thus \(M_t\) has a finite limit. Equation (C.1) is bounded above by \(M_t\). For any fixed \(H\) place identical maximizing height-\(H\) trees at the bottom of a depth-\(t\) tree. The first \(H\) contributions converge to \(M_H\), and all others are nonnegative. Taking first the lower limit in \(t\), then \(H\to\infty\), proves that (C.1) has the same limit. No limiting optimizer or exchange of an infinite maximum with a sum is required.

\subsection{Free-root pruning}

Changing one coordinate by \(\Delta\) changes each unnormalized complex Fourier coefficient by a vector of modulus \(|\Delta|\). The reverse triangle inequality gives
\[
 |\Delta d_q|\le(q-1)|\Delta|/q .
\]
This bound is sharp at the zero word. In the subtree recursion average the child values and add \(q^{-2h+2}d_q(v)\). Scale a height-\(h\) value by \(q^{2h}\), and center by the free maximum at this height. Start at height zero with \(A_0(\pm1)=0\). On words of previously retained child states compute
\[
 B_h(s)=\max_{\sum v_i=s}\big(q\sum_i A_{h-1}(v_i)+q^2d_q(v)\big),\quad
 m_h=\max_s B_h(s),\qquad A_h(s)=B_h(s)-m_h .
\]
In fact the scaled contribution of the previous free maximum is \(q^{2h}M_{h-1}\). Thus once pruning is justified, \(M_t=\sum_{h=1}^t m_h q^{-2h}\).

Replace the subtree with sum \(s\) by a winning one of sum \(r\). In its own scaled units the gain is at least \(B_h(r)-B_h(s)\). At the \(j\)-th ancestor only one child sum changes, by \(r-s\). Relative to the replaced subtree's averaging weight this ancestor carries a factor \(q^j\), and its local scaling contributes \(q^{2-2j}\). Thus it can lose at most \(q^{2-j}(q-1)|r-s|/q\). Through \(N\) ancestors the coefficient sums to
\[
 \sum_{j=1}^{N}(q-1)q^{1-j}=q-q/q^N<q,\qquad
 \sum_{j\ge1}q^{2-j}(q-1)/q=q.
\]
Therefore \(B_h(r)-B_h(s)>q|s-r|\) strictly improves the whole free tree. Induct up from the leaves in any finite optimum. All its lower subtrees may already be taken to use retained states and achieve their conditional optima over retained children, since substitution at unchanged sum leaves every ancestor unchanged. The strict improvement excludes a discarded sum at the next height, independently of any later ancestor restrictions. This proves the claimed recursion for free maxima. We keep equality in the test. Sign reversal preserves all scores, and the nearest choice of sign suffices when comparing nonnegative sums.

\subsection{Exact finite certificate}

For cyclic autocorrelations \(a,b,c,d\) at lags \(0,1,2,3\), expansion of squared Fourier moduli and pairing conjugate characters gives
\[
\begin{aligned}
 25d_5(v)&=5\sum_\pm\sqrt{2(2a-b-c\pm(b-c)\sqrt5)},\\
 36d_6(v)&=6(2\sqrt{a+b-c-d}+2\sqrt{a-b-c+d}+\sqrt{a-2b+2c-d}).
\end{aligned}
\]
For five the two doubled cosines are \((-1\pm\sqrt5)/2\), for six the real character has alternating signs. These formulas use unnormalized autocorrelations. The following words are winners, listed in the order of the retained nonnegative sums. The last column gives the nonnegative free maximizer. Negation supplies every negative state.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{lrrr}\toprule
\(q,h\) & Sums & Winning child sums & Best\\\midrule
5,1 & 1,3 & \((1,1,1,-1,-1)\), \((1,1,1,1,-1)\) & 1\\
5,2 & 1,3,5 & \((1,1,1,1,-3)\), \((3,1,1,-1,-1)\), \((3,3,-1,1,-1)\) & 1\\
5,3 & 1,3,5 & \((1,1,1,1,-3)\), \((5,1,-1,-1,-1)\), \((5,1,1,-1,-1)\) & 1\\
5,4--5 & 1,3,5 & \((5,-1,-1,-1,-1)\), \((5,1,-1,-1,-1)\), \((5,1,1,-1,-1)\) & 1\\
6,1 & 0,2,4 & \((1,1,-1,1,-1,-1)\), \((1,1,1,-1,1,-1)\), \((1,1,1,1,1,-1)\) & 0\\
6,2 & 0,2,4 & \((2,0,0,0,0,-2)\), \((2,0,0,0,0,0)\), \((4,0,0,0,0,0)\) & 2\\
6,3 & 0,4,8 & Double the words at \(6,1\) & 0\\\bottomrule
\end{tabular}\end{center}

For reproducibility, the Bellman loop starts with the keys $\{-1,1\}$, forms the Cartesian power, and retains exactly the undominated sums, together with their negatives. The verifier enumerates the full signed Cartesian powers, skipping only negative totals. It groups words at each target by sorted absolute children and the radical arguments, ignoring the order of equal-weight roots. Those data imply identical scores. Each listed word is checked for availability and total. On retained targets its type beats every other type when one exists. On discarded targets some retained target beats even the upper bound for the maximum by the required distance plus a positive surplus.

For the interval proof put \(S=10^{24}\), \(I=S^2=10^{48}\). For a five-ary argument \(t\pm u\sqrt5\), use \(r={\rm isqrt}(5I^2)\), then order \(tI\pm ur,\ tI\pm u(r+1)\) as \(l,h\). Since the argument is a nonnegative squared modulus, enclose \(S\sqrt{t\pm u\sqrt5}\) by \([{\rm isqrt}(\max(0,l)),{\rm isqrt}(h)+1]\). For six use the integer arguments times \(I\) directly. Each local interval after all coefficients has width at most 1000 in these units, checked exhaustively. Add intervals with their positive coefficients, take maxima of each endpoint, and subtract the opposite endpoints on centering. The width after \(h\) steps is at most \(2000\sum_{i=0}^{h-1}72^i\) units. Even at \(h=5\) this is less than \(10^{-10}S\). Exact zeros at the proved maximizing state are restored.

The counts of nonnegative targets are \(3,8,13,13,13\) and \(4,13,13\). The minimum lower endpoint of the winning gap exceeds \(0.052\), and the minimum lower endpoint of the discard surplus exceeds \(3.039\). For six there are exact boundary ties
\(B_h(2)-B_h(4)=12\) for \(h=1,2\), and \(B_3(4)-B_3(8)=24\). These comparisons are separately verified by formal coefficient arithmetic. No tie depends on how an interval is rounded.

\subsection{Stability and exact sums}

For five use coefficient vectors in
\[
 (1,\sqrt5,\sqrt{7+2\sqrt{11}},\sqrt{15+2\sqrt{55}},\sqrt{17+2\sqrt{61}}).
\]
The radical conversion follows by squaring the sum of the two positive roots to get \(2t+2\sqrt{t^2-5u^2}\). The five increments are
\[
 \begin{gathered}(0,20,0,0,0),\quad(280,-100,0,0,0),\quad(-320,0,100,0,0),\\
 \quad(4720,-1500,-500,100,0),\quad(-480,0,0,100,0).\end{gathered}
\]
At heights four and five all three displayed winners have identical absolute child multisets. Centering cancels that common contribution, leaving identical normalized tables \(A_4=A_5\) on identical signed sets. Hence every later increment equals \(m_5\). Summing \(\sum_{h=1}^4 m_h/25^h + m_5/(24\cdot25^4)\) gives
\[
 \boxed{\alpha_5^\infty=\frac{6868}{15625}+\frac{1988}{625\sqrt5}
 +\frac{16\sqrt{7+2\sqrt{11}}}{3125}
 +\frac{\sqrt{15+2\sqrt{55}}}{3750}}.
\]

For six use \((1,\sqrt3)\). The increments are \((36,24),(276,-144),(72,48)\). The winning words at height three use only children of absolute value 2, the maximizing state at height two. Their centered child contributions vanish. Thus \(A_3(2s)=2A_1(s)\) and \(m_3=2m_1\). Doubling all arguments and scores doubles every candidate, centered score and dominance threshold. Consequently \(m_{h+2}=2m_h\) for every \(h\ge1\). The two-step ratio is \(2/6^4=1/648\). Summing \((m_1/36+m_2/1296)\cdot648/647\) gives
\[
 \boxed{\alpha_6^\infty=\frac{786+360\sqrt3}{647}}.
\]

\section*{Verification Artifacts, Code Availability, and Methodology}
The archive (version 2.0.0) has concept DOI \href{https://doi.org/10.5281/zenodo.24977554}{\texttt{10.5281/zenodo.24977554}}. The claim index assigns each result to its proof, a finite certificate or an illustrative computation. The exhaustive slope calculation is a finite step of the cover proof. Separate programs compare smooth and affine traces, enumerate finite Fourier spectra, and certify the pruning tables and their periodic tails. The Lean certificates include Fourier sensitivity, the finite ancestor sum and the replacement inequality. The programs use integer, rational and polynomial arithmetic. The Lean source records the axioms of each checked declaration. Language models assisted with drafting, symbolic exploration and preparation of the verification programs.

\end{document}